\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Conditional negative association for generalized interval urn measures}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\title{Conditional negative association for generalized interval urn measures}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Place labelled balls independently in urns, with an arbitrary distribution
for each ball. Given interval restrictions on the counts in any subset
of the urns, we prove that the remaining counts are negatively associated.
Consequently, recording only the interval containing each count gives
a conditionally negatively associated vector for every choice of
interval partitions. This answers Question~13 of Kahn and Neiman and
Question~7.1 of Chan. The key observation is that the monotonicity of
conditional means with respect to interval endpoints controls the
covariance with each restricted count. Conservation of the total count
then supplies a coordinate for a Feder--Mihail induction.
\end{abstract}

\section{The interval question}

Suppose we learn only that an urn contains between two and five balls.
Even if two increasing events on other urns are negatively correlated
at each of the four counts, averaging the four inequalities need not
suffice. The two conditional probabilities may rise and fall together.
We prove that negative association survives such interval information
even when each ball has its own placement law.

Let $\sigma(1),\ldots,\sigma(m)$ be independent random variables in
$[n]=\{1,\ldots,n\}$, with
\[
 \Prob(\sigma(i)=j)=p_{ij},\qquad p_{ij}\ge 0,\qquad
 \sum_{j=1}^n p_{ij}=1.
\]
Ball $i$ goes to urn $\sigma(i)$. Write $B_j=|\sigma^{-1}(j)|$ and
$B_U=(B_j)_{j\in U}$. For a set $S\subseteq[n]$ and integer endpoints
$a,b\in\Z^S$, put
\[
 D_S(a,b)=\{a_j\le B_j\le b_j\text{ for all }j\in S\}.
\]
Call the urns outside $S$ free. We write $\E_D$, $\Cov_D$ and $\Var_D$
for expectation, covariance and variance under conditioning on an event
$D$ of positive probability. Increasing means nondecreasing in the
coordinatewise order.

\begin{theorem}\label{thm:counts}
Let $S,U,V\subseteq[n]$ be pairwise disjoint. Suppose that
$D=D_S(a,b)$ has positive probability. Then for all increasing
$f:\Z^U\to\R$ and $g:\Z^V\to\R$,
\begin{equation}\label{eq:NA}
 \Cov_D\big(f(B_U),g(B_V)\big)\le 0 .
\end{equation}
\end{theorem}

For each urn $j$ choose integer cut points
\[
 0=c_0(j)<c_1(j)<\cdots<c_{k_j}(j)=m+1.
\]
Let $X_j=t$ when $c_t(j)\le B_j<c_{t+1}(j)$, with $0\le t<k_j$.
The law of $X$ is a generalized interval urn measure.

\begin{corollary}\label{cor:CNA}
The vector $X$ is conditionally negatively associated. For any pairwise
disjoint $S,U,V$, any $D=\{X_S=x_S\}$ of positive probability, and any
increasing events $A$ and $H$ determined respectively by $X_U$ and $X_V$,
\[
 \Prob(A\cap H\mid D)\le \Prob(A\mid D)\Prob(H\mid D).
\]
This includes $S=\varnothing$ and arbitrary two-interval partitions.
\end{corollary}

\begin{proof}
Take $a_j=c_{x_j}(j)$ and $b_j=c_{x_j+1}(j)-1$ for $j\in S$.
Then $D=D_S(a,b)$. The map taking a count to its interval index
is increasing. Extend it to $\Z$ by keeping its values constant below
$0$ and above $m$. Composing the two event indicators with the respective
coordinate maps gives increasing functions $f$ and $g$ in
Theorem~\ref{thm:counts}. Their conditional covariance is the difference
between the two sides of the asserted inequality.
\end{proof}

Kahn and Neiman proved the corollary for identically distributed balls
\cite[Theorem~2]{KN}. For general placement laws they established
conditional negative correlation for pairs of coordinates
\cite[Theorem~14]{KN} and asked about negative association
\cite[Question~13]{KN}. They also reported an affirmative answer when
each ball has only two possible destinations \cite[pp.~16--17]{KN}.
Chan proved conditional negative association for nonempty-urn indicators
and for exact counts \cite[Theorems~1.2 and~1.3]{Chan}. In posing the
threshold and interval questions again \cite[Section~7.1]{Chan}, he
noted without proof that his argument extends to partitions in which
every interval has width one or two.

We follow Chan \cite[Section~6]{Chan} in splitting free urns by ball
label to obtain binary counts. To find a coordinate for the induction,
we use the fact that any increase in the total count in $U$ must be
balanced by a decrease elsewhere. The key is to control the covariance
of $f(B_U)$ with \emph{each} count outside $U$, even a count confined
to an interval. This avoids the normalized matching question about
sets of ball labels \cite[Question~17]{KN}. We also leave aside the
more general question about grouped placement indicators
\cite[Question~16]{KN}.

\section{Moving the endpoints}

We give a self-contained count version of the monotonicity principle
of Kahn and Neiman \cite[Theorem~14]{KN}, whose formulation concerns
the set of balls in a distinguished urn. The deletion step is the
marking identity of \cite[Observation~7]{KN}. For related induction
arguments with one-sided bounds and exact counts, see Hu and Xie
\cite[Theorem~2.2]{HX}.

\begin{lemma}\label{lem:move}
Fix disjoint $S,U$ and an increasing $f:\Z^U\to\R$. Write $F=f(B_U)$.
If $a\le a'$ and $b\le b'$ coordinatewise, and both conditioning events
have positive probability, then
\begin{equation}\label{eq:move}
 \E_{D_S(a,b)}F\ \ge\ \E_{D_S(a',b')}F .
\end{equation}
\end{lemma}

\begin{proof}
Induct on the number of balls, allowing arbitrary finite label sets.
With no balls $F$ is constant. Assume the lemma for one fewer ball,
uniformly in all the other data.

First fix an urn $k\notin U$ and any interval restrictions
$R=D_C(a,b)$ on a set $C$ disjoint from $U\cup\{k\}$. Write
$R_r=R\cap\{B_k=r\}$. We claim that for any $s<t$ with
$\Prob(R_s)\Prob(R_t)>0$,
\begin{equation}\label{eq:layer}
 \E_{R_s}F\ \ge\ \E_{R_t}F .
\end{equation}
On $R_t$ mark a uniformly chosen ball in urn $k$. This is possible
since $t>s\ge0$. Write $B^{(-i)}$ for the counts obtained by omitting
ball $i$, and put
\[
 T_i=\{B^{(-i)}_k=t-1,\quad
          a_\ell\le B^{(-i)}_\ell\le b_\ell\ (\ell\in C)\}.
\]
For any event $W$ depending only on the other balls, the probability
under $R_t$ that $i$ is marked and $W$ occurs is
\[
 \frac{p_{ik}}{t\,\Prob(R_t)}\Prob(T_i\cap W).
\]
Indeed, the mark contributes the factor $1/t$ and the placement of $i$
is independent of the other placements. Thus for every mark $i$ of
positive probability the remaining balls have their original law
conditioned on $T_i$. As $k\notin U$, the upper mean $\E_{R_t}F$ is a
weighted average of the numbers
\[
 M_i=\E_{T_i} f(B^{(-i)}_U)
\]
over these marks.

Fix one such $i$. In the lower layer $R_s$, expose the destination $j$
of this same ball. In each positive-probability branch the remaining
balls have their original law conditioned on
\[
 L_{ij}=\left\{
 \begin{aligned}
  &B^{(-i)}_k=s-\ind_{\{j=k\}},\\
  &a_\ell-\ind_{\{j=\ell\}}\le B^{(-i)}_\ell
      \le b_\ell-\ind_{\{j=\ell\}}\quad(\ell\in C)
 \end{aligned}\right\}.
\]
This follows again by independence. Both endpoints in every coordinate
of $L_{ij}$ are at most the corresponding endpoints of $T_i$, since
$s-\ind_{\{j=k\}}\le t-1$. The induction hypothesis on $C\cup\{k\}$
therefore gives
\[
 \E_{L_{ij}}f(B^{(-i)}_U)\ge M_i .
\]
Restoring ball $i$ at $j$ can only increase the test function. Averaging
over $j$ gives $\E_{R_s}F\ge M_i$ for each possible mark $i$. Averaging
over the marks proves \eqref{eq:layer}. This comparison uses no
intermediate layers and discards all branches of zero probability.

Now hold the restrictions on all but one urn of $S$ fixed. The mean
over an interval in the remaining urn is an average of the layer
means in \eqref{eq:layer}, weighted by their probabilities. Raising
the upper endpoint adds only layers with means at most the previous
average. Raising the lower endpoint removes only layers with means
at least the retained average. To pass between the two boxes in
\eqref{eq:move}, first raise all upper endpoints one at a time, then
all lower endpoints. Every box in the first phase contains the initial
box and every box in the second contains the final one. All conditional
means used in this argument are therefore defined. This proves the
induction step.
\end{proof}

\section{Choosing a coordinate for the induction}

Let $S,U,V,D,f,g$ be as in Theorem~\ref{thm:counts}, and put
$F=f(B_U)$ and $G=g(B_V)$. We first show that
\begin{equation}\label{eq:outside}
 \Cov_D(F,B_k)\le0\qquad(k\notin U).
\end{equation}
In particular, $k$ may belong to $S$. In that case keep the constraints
on $S\setminus\{k\}$ and replace the interval at $k$ by a singleton.
If $k$ is free, just add the singleton constraint. In either case
Lemma~\ref{lem:move} shows that
\[
 h(r)=\E_{D\cap\{B_k=r\}}F
\]
is decreasing on the support of $B_k$ under $D$. For independent copies
$Y,Y'$ of that conditional count we have
\[
 2\Cov_D(F,B_k)=
 \E\big[(h(Y)-h(Y'))(Y-Y')\big]\le0,
\]
by expanding the product and conditioning on the count.

Since $\sum_k B_k=m$ identically, \eqref{eq:outside} gives
\[
 \sum_{k\in U}\Cov_D(F,B_k)
 =-\sum_{k\notin U}\Cov_D(F,B_k)\ge0 .
\]
Thus if $U$ is nonempty we can choose $k\in U$ with
\begin{equation}\label{eq:signs}
 \Cov_D(F,B_k)\ge0,\qquad \Cov_D(G,B_k)\le0 .
\end{equation}
The second inequality follows from \eqref{eq:outside} applied to $G$,
since $k\notin V$.

\begin{lemma}\label{lem:binary}
Theorem~\ref{thm:counts} holds if each $B_j$ for $j\in U$ takes values
in $\{0,1\}$ almost surely under $D$.
\end{lemma}

\begin{proof}
We use a Feder--Mihail induction on $|U|$, with arbitrary interval
restrictions throughout. For $U=\varnothing$, $F$ is constant.
Otherwise choose $k$ as in \eqref{eq:signs} and put $Y=B_k$.
For each $r$ with $\Prob(D\cap\{Y=r\})>0$, the event
$D_r=D\cap\{Y=r\}$ adds one interval restriction, on urn $k$.
Fixing the $k$th argument of $f$ at $r$ leaves an increasing function
on $U\setminus\{k\}$, whose counts are still binary under $D_r$.
The induction hypothesis gives $\Cov_{D_r}(F,G)\le0$.

If $Y$ is constant under $D$, this proves the claim. Otherwise,
each conditional mean $\E_D[F\mid Y]$ and $\E_D[G\mid Y]$ is affine
in $Y$ on its two values. Taking covariance with $Y$ shows that
their slopes are $\Cov_D(F,Y)/\Var_D(Y)$ and
$\Cov_D(G,Y)/\Var_D(Y)$, respectively. Decomposing the covariance
into the average within the two layers and the covariance of their
means now gives
\[
 \Cov_D(F,G)
 =\sum_{r=0}^1\Prob(Y=r\mid D)\Cov_{D_r}(F,G)
   +\frac{\Cov_D(F,Y)\Cov_D(G,Y)}{\Var_D(Y)}
 \le0
\]
by \eqref{eq:signs}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counts}]
For nonbinary counts the conditional means need not be affine, so
we reduce to the binary case. Following Chan \cite[Section~6.1]{Chan}, we keep the urns in $S$ intact and replace
each free urn $j$ by urns $(i,j)$ indexed by the balls. If
$\sigma(i)=j$ with $j$ free, send ball $i$ to $(i,j)$ instead.
This deterministic change for each ball preserves independence.
Every new urn $(i,j)$ has count $Y_{ij}=\ind_{\{\sigma(i)=j\}}$.
The event $D$ is unchanged, and $B_j=\sum_iY_{ij}$ for every free $j$.

Composing $f$ and $g$ with these sums yields increasing functions on
the disjoint sets $[m]\times U$ and $[m]\times V$ of new urns. Their
values are exactly $F$ and $G$. Lemma~\ref{lem:binary} in the refined
model proves \eqref{eq:NA}.
\end{proof}

\section*{Scope of the formalization}
In Lean~4, Theorem~\ref{thm:counts} is
\texttt{Urn.conditional\_negative\_association}. For $M_D(H)=\E[\ind_D H]$
it uses the equivalent inequality
\[
 M_D(FG)\Prob(D)\le M_D(F)M_D(G),
\]
obtained by multiplying \eqref{eq:NA} by $\Prob(D)^2$. This form
also holds trivially at zero mass. The theorem
\texttt{Urn.interval\_cna} specializes the result to cut points and
increasing events as in Corollary~\ref{cor:CNA}.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.


\begin{thebibliography}{3}
\raggedright
\bibitem{Chan}
S.~H.~Chan,
\emph{Normalized matching property for competing urn models},
\href{https://arxiv.org/abs/2509.06273v1}{arXiv:2509.06273v1} (2025).
\bibitem{HX}
T.~Hu and C.~Xie,
\emph{Negative dependence in the balls and bins experiment with
applications to order statistics},
\href{https://doi.org/10.1016/j.jmva.2005.09.008}{J. Multivariate Anal.
\textbf{97} (2006), 1342--1354}.
\bibitem{KN}
J.~Kahn and M.~Neiman,
\emph{Conditional negative association for competing urns},
\href{https://doi.org/10.1002/rsa.20395}{Random Structures Algorithms
\textbf{41} (2012), 262--281}.
Numbering follows \href{https://arxiv.org/abs/1001.0610v1}{arXiv:1001.0610v1}.
\end{thebibliography}
\end{document}